\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{17 December 2026}
\title{Arbitrarily long squares that remain square\\after a base-47 digit shift}
\hypersetup{pdftitle={Arbitrarily long squares that remain square after a base-47 digit shift},
 pdfauthor={Aafi Khan Malek},pdfkeywords={repunit, digit shift, OEIS A402459, Lean}}
\begin{document}
\maketitle

\begin{abstract}
For every $k\ge0$ we construct two squares of length $4k+2$ in base 47
such that each digit of the second exceeds the corresponding digit of
the first by one. Factoring a repunit gives the two roots. To exclude
carries at every position, we scale the first square and use a modulus
for which all positive powers of 47 take just two residues.
\end{abstract}

\section{A fixed base and unbounded lengths}

In base 47, increasing each digit of $23699^2$ by one gives $28213^2$.
Writing the most significant digit first, we have
\[
\begin{aligned}
23699^2 &= 561642601 = (2,21,4,28,45,27)_{47},\\
28213^2 &= 795973369 = (3,22,5,29,46,28)_{47}.
\end{aligned}
\]
Neupane's sequence A402459~\cite{oeis} records the least qualifying
square in each base. An accompanying observation suggests a five-digit
bound in bases 4 through 200. The example rules out that bound for
arbitrary solutions. The least square in each base is a different question.
Earlier work~\cite{short} classified the bases admitting two-digit pairs.
Here we fix the base and vary the length.

\begin{theorem}\label{thm}
Let $k$ be a nonnegative integer, $m=2k+1$ and $q=47^m$. Then
\[
 x=\frac{21q+25}{92},\qquad y=\frac{25q+21}{92}
\]
are integers. Both $x^2$ and $y^2$ have exactly $2m$ digits in base 47,
and increasing each digit of $x^2$ by one without carrying gives $y^2$.
\end{theorem}

\paragraph{Construction.}
The desired increment is the repunit of length $2m$. Factor it as
\[
 1+47+\cdots+47^{2m-1}=\frac{q^2-1}{46}
 =\frac{q-1}{23}\cdot\frac{q+1}{2}.
\]
Taking these factors as $y-x$ and $y+x$, respectively, gives the
stated formulas. Since $47^2\equiv1\pmod{92}$, we have
$q\equiv47\pmod{92}$ and both numerators are divisible by 92.
Also $q/5<x<y<q$. As $25<47$, both squares lie strictly between
$47^{2m-1}$ and $47^{2m}$. It remains to rule out the digit 46 in $x^2$.

\newpage
\section{Detecting a carry with two residues}

Number the positions from the right, starting at zero. We scale the
square by $D=92^2=8464$ to remove its denominator. The modulus
$M=47\cdot368=17296$ satisfies two useful relations,
\[
 47D=23M,\qquad 47^3-47=6M.
\]
The first converts a forbidden digit into an interval of residues.
The second makes the residue calculation independent of the length.

\begin{lemma}\label{test}
Let $z$ be a nonnegative integer. If the digit of $z$ at position $j$
is 46, then the least nonnegative residue of
$\lfloor Dz/47^j\rfloor$ modulo $M$ is at least $8832$.
\end{lemma}
\begin{proof}
Write $\lfloor z/47^j\rfloor=47a+46$. Multiplying the defining
inequalities by $D$ gives
\[
 47D(a+1)-D\ \le\ \left\lfloor Dz/47^j\right\rfloor\ <\ 47D(a+1).
\]
The upper endpoint is a multiple of $M$ and $D<M$. The least possible
residue in this interval is $M-D=8832$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm}]
We have $Dx^2=441q^2+1050q+625$. Write
$\lfloor Dx^2/47^j\rfloor=P+t$ using the following two divisions.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}llll@{}}
\toprule
Position & $P$ & $P\bmod M$ & $t$\\
\midrule
$0\le j<m$ & $(441q+1050)47^{m-j}$ & $3055,5217$
 & $\lfloor625/47^j\rfloor$\\
$m\le j<2m$ & $441\cdot47^{2m-j}$ & $3431,5593$
 & $\lfloor(1050q+625)/47^j\rfloor$\\
\bottomrule
\end{tabular}
\end{center}
Each exponent of 47 in the column for $P$ is positive. Modulo $M$, odd
powers reduce to 47 and positive even powers to 2209. Substituting these
two values and $q\equiv47\pmod M$ gives the displayed residues.
In the first row $0\le t\le625$. In the second row $47^j\ge q$, so
$0\le t\le1675$. Thus the residue of $P+t$ is at most
$5593+1675=7268<8832$. Lemma~\ref{test} excludes 46 at every position.
Adding the repunit now gives the claimed digit shift.
\end{proof}

\paragraph{Verification.}
Lean 4.36.0 checks Theorem~\ref{thm} as \texttt{LongShifts.family},
including both length bounds and every digit equality~\cite{lean}.
A separate Python replay checks 251 pairs through length 1002.
OpenAI Codex (GPT-6) assisted with the search, construction, proof,
formalization, checks and writing.

\end{document}